\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{url}
\usepackage{booktabs}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\makeatletter

\def\verbatim@font{\normalfont\ttfamily\footnotesize}
\makeatother
\newcommand{\hash}[1]{{\scriptsize\path{#1}}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\dDL}{\delta_{\mathrm{DL}}}
\newcommand{\acrit}{a_{\mathrm{crit}}}
\DeclareMathOperator{\area}{area}

\begin{document}

\title[Densest packing of congruent regular heptagons]{Every packing of congruent regular heptagons has density at most the Kuperberg double-lattice density: a computer-assisted proof with a stored per-box certificate}

\author{Lee Marshall}
\address{Independent researcher}
\email{leemarshall1113@gmail.com}
\date{December 2026}

\begin{abstract}
Let $u=\cos(\pi/7)$. We prove that every packing of congruent regular heptagons in the plane has density at most $\dDL=\tfrac{2}{97}(-111+492u-356u^2)=0.892690686126508\ldots$, the density of the Kuperberg double-lattice packing. Kallus and Kusner proved that this packing is locally optimal. The proof follows the method of Hales and Kusner for the regular pentagon: a Delaunay-triangle area argument reduces the theorem to a finite family of inequalities on triples of heptagons, and these are closed by interval computation. At the double lattice the inequality is an equality, so it holds with no uniform positive margin nearby; a separate local argument with a certified tube of 1,530 charts handles that neighbourhood. The interval computation is stored as a per-box certificate: 99 tapes, with one record for every node of the box tree (about 130 million nodes, of which about 65 million are leaves). A separate checker, written for Arb ball arithmetic (python-flint), re-derives every box from the root and re-proves every leaf.
The tube checker first used binary64 keys to select some Arb extrema. A version that compares exact endpoints was replayed on 27 December 2026. It certified all 1,530 charts and 1,529 pairs of consecutive charts, with per-chart rows byte-identical to those the certificate reads. The replay was run by the author's AI pipeline and is not an independent human review. AI systems (Claude and Codex), working under the author's direction, generated the lemmas and proofs, the producer and checker code, and the certificates. To the author's knowledge no human referee has read the proof or the code. A third party has re-run the interval computation of an earlier release (not of this certificate) with its own code \cite{BC26}. The AI disclosure and the open items are stated in Sections~\ref{sec:limits} and~\ref{sec:ai}.
\end{abstract}

\maketitle

\section{Introduction}

A \emph{packing} of the plane by congruent regular heptagons is a family of heptagons with pairwise disjoint interiors. G.~Kuperberg and W.~Kuperberg constructed a double-lattice packing of the regular heptagon \cite{KK90}. Its density is
\[
\dDL=\frac{2}{97}\bigl(-111+492u-356u^{2}\bigr),\qquad u=\cos(\pi/7),
\]
so $\dDL=0.892690686126508\ldots$.
Kallus and Kusner proved that this packing is a local optimum among all packings \cite{KaKu16}. Whether it is globally optimal was open. Hales and Kusner proved the corresponding statement for the regular pentagon \cite{HK16}. The regular heptagon is also a local minimum of the double-lattice density among convex bodies \cite{Ka15}.

\begin{theorem}\label{thm:main}
Every packing of congruent regular heptagons in the plane has density at most $\dDL$.
\end{theorem}

Kallus conjectured that the regular heptagon is a local minimum of the packing density among planar convex bodies, and observed that this would follow immediately if its packing density equalled its double-lattice density \cite[Sec.~4]{Ka15}. Theorem~\ref{thm:main} supplies this (Corollary~\ref{cor:pessimum}).

The proof is computer-assisted and has not been refereed. The inequality near the double lattice (statement (M-on) below) is proved by Theorem~\ref{thm:tube}, whose side conditions are certified by the tube check. The first version of that checker used binary64 keys to select some Arb extrema; the version with exact endpoint comparisons was replayed on 27 December 2026 and passed (Section~\ref{sec:replay}). The replay was run by the author's AI pipeline, not by an independent human reviewer.

The density is the upper density defined in Section~\ref{sec:L1}.

\subsection*{Method}
We follow \cite{HK16}. After a saturation step, the centres of the heptagons have Delaunay triangles of circumradius at most~$2$ (the heptagons have circumradius~$1$). The density is an average over these triangles of a local quantity, and it suffices to show that a certain adjusted area of every triangle is at least $\acrit:=A/(2\dDL)$, where $A$ is the area of the heptagon. For a triangle whose three heptagons are in a given position this is an inequality in six real variables. It is closed by interval branch and bound, except in a neighbourhood of the double lattice, at which it holds with equality; there the inequality is proved by a local convexity argument along the one-parameter flex of the double lattice.

Earlier public versions of this argument by the author \cite{Ma26note,Ma26repo} stored no per-box proof object and were not refereed; here every leaf box of the branch and bound is recorded on a tape and re-proved by a separate checker in Arb ball arithmetic (Section~\ref{sec:cert}).

\subsection*{Independent check of an earlier release}\label{sec:intro-check}
After the Zenodo note appeared, Bo Chen published an independent re-verification of release v1.0.1 of that note \cite{BC26} (GitHub repository, commits of 14--15 December 2026 (UTC)). It re-ran an interval sweep over the 99 root boxes in C++17 and an Arb check of the 1,530 charts, taking the note's charts and regions as input; it presents this as a verification of the note's bound, not as a separate result. Its audit also pointed out that a maximum over overlapping Arb balls, chosen by comparison or by a rounded binary64 key, need not be an upper bound; that defect is the reason for the exact-endpoint replay (Section~\ref{sec:replay}). It checked v1.0.1, not the certificate or the checker build described here, and it does not replace a human referee.

\subsection*{Layout}
Sections~\ref{sec:setup}--\ref{sec:L5} give the reduction (lemmas L1--L5). Section~\ref{sec:tube} proves the inequality near the double lattice. Section~\ref{sec:cert} summarises the computation and its verification; the details are in the technical companion~\cite{Ma26tech}. Sections~\ref{sec:limits} and~\ref{sec:ai} state what is not established and how the work was produced. Appendix~\ref{sec:chartmap} gives the map from canonical boxes to chart coordinates.

\section{Setup and constants}\label{sec:setup}

Put $u=\cos(\pi/7)$ and $A=\tfrac72\sin(2\pi/7)=2.7364101886\ldots$, the area of the regular heptagon of circumradius~$1$. Let
\[
\acrit:=\frac{A}{2\dDL}=1.5326754446782212\ldots,\qquad \tau:=1.5326754446782214,
\]
where $\tau$ is the binary64 number used as the branch-and-bound target (the decimal shown is its shortest form; its exact value is $1.53267544467822136589\ldots$). Then $\tau-\acrit\ge 1.528\times10^{-16}>0$ (Arb, enclosure $[1.52817704949\times10^{-16}\pm 2.51\times10^{-28}]$ from the coverage check under \path{polycheck_144.py}, see Section~\ref{sec:cert}). Let $R_{\mathrm{TH}}:=2u\sqrt2=2.5483247845\ldots$.

For a centre $c\in\R^2$ and an angle $t$ let $H(c,t)=\operatorname{conv}\{c+(\cos(t+2\pi k/7),\sin(t+2\pi k/7)):k=0,\dots,6\}$. Then $H(c,t)=H(c,t+2\pi/7)$, so orientations are taken modulo $2\pi/7$. Here $B(c,r)$ is the closed disc of radius $r$ about $c$; the heptagon lies in $B(c,1)$ and contains $B(c,u)$.

\subsection{The pair transfer $f$}
For an ordered pair $(H(c_i,t_i),H(c_j,t_j))$ put $r=|c_j-c_i|$, $\varphi=\arg(c_j-c_i)$, $a=t_i-\varphi$, $b=t_j-\varphi$ (mod $2\pi/7$). The \emph{edge configuration} is $(r,a,b)$. Let $R(r,a,b)=(r,b+\pi/7,a+\pi/7)$, $m(r,a,b)=(r,\pi/7-b,\pi/7-a)$, $S(r,a,b)=(r,-a,-b)$.

Let $g$ be a function of the form
\[
g(r,a,b)=\sum_{k\le 3}\sum_{j_a,j_b}c_{k,j_a,j_b}\,T_k(x(r))\,F_{j_a}(7a)\,F_{j_b}(7b),\quad x(r)=\frac{2r-2u-4}{4-2u},
\]
with $T_k$ Chebyshev polynomials and $(F_0,\dots,F_4)=(1,\cos,\sin,\cos 2\cdot,\sin 2\cdot)$. There are $4\cdot5\cdot5=100$ coefficients (degrees $D_R=3$, $D_F=2$), stored in the file \path{runs/f_w030.npy}. One coefficient (index~9) is replaced by $c_9+\mu$, where $\mu$ is a real correction. Throughout, $\mu=\mu^*$, the number defined exactly in Section~\ref{sec:tube} (the ``exactification''); $\mu^*\approx-1.168485374\times10^{-12}$ and lies in the interval $M$ with binary64 endpoints nearest to $-1.1684855\times10^{-12}$ and $-1.1684853\times10^{-12}$. The interval computations are carried out with all of $M$ in place of $\mu^*$. Define
\[
f=g-g\circ R+g\circ m-g\circ S.
\]

\begin{lemma}[symmetries]\label{lem:sym}
Modulo $2\pi/7$ in $a$ and $b$: $R^2=m^2=S^2=\mathrm{id}$, $mR=S$, $SR=m$; $f\circ R=-f$, $f\circ m=f$, $f\circ S=-f$. In particular $f=0$ on configurations fixed by $R$ (that is $b=a+\pi/7$, a point-reflected pair) and on configurations fixed by $S$ ($a,b\in\{0,\pi/7\}$). For $r\in[2u,4]$, $|f|\le 4(|c|_1+|\mu^*|)<0.2436$.
\end{lemma}
\begin{proof}
The relations among $R,m,S$ are direct substitutions, using $-\pi/7\equiv\pi/7$. For instance $m(R(a,b))=m(b+\pi/7,a+\pi/7)=(-a,-b)$. Then $f\circ R=g\circ R-g\circ R^2+g\circ mR-g\circ SR=g\circ R-g+g\circ S-g\circ m=-f$, and similarly for $m$ and $S$. At a fixed point $p$ of $R$, $f(p)=f(Rp)=-f(p)$, so $f(p)=0$; likewise for $S$. For $r\in[2u,4]$, $|x(r)|\le 1$, so $|T_k|\le1$, and each $F$ has modulus at most~$1$. So $|g|\le |c|_1+|\mu^*|$ and $f$ is a sum of four copies of $\pm g$. Here $|c|_1<0.06088$, and $|\mu^*|<1.2\times10^{-12}$, so $4(|c|_1+|\mu^*|)<0.2436$ (the sum of the absolute values of the stored coefficients is $0.06087503\ldots$).
\end{proof}

\begin{lemma}[reversal and mirror]\label{lem:rev}
The reversed edge $j\to i$ has configuration $R(r,a,b)$. If a configuration is reflected in a line and relabelled counterclockwise, each counterclockwise edge of the image carries $m$ applied to the configuration of the corresponding original edge.
\end{lemma}
\begin{proof}
Reversal: $\varphi_{ji}=\varphi_{ij}+\pi$, so $a'=t_j-\varphi-\pi$, $b'=t_i-\varphi-\pi$, and $-\pi\equiv\pi/7$ modulo $2\pi/7$ gives $(a',b')=(b+\pi/7,a+\pi/7)$. Mirror: reflect in the $y$-axis (any reflection is this one up to a rigid motion). Angles $t$ go to $\pi-t$ and directions $\varphi$ to $\pi-\varphi$, so the image of edge $i\to j$ has $(a,b)\to(-a,-b)$ and is clockwise. The counterclockwise edge is its reverse, with configuration $R(r,-a,-b)=(r,\pi/7-b,\pi/7-a)=m(r,a,b)$.
\end{proof}

\subsection{Triangle functionals}
A \emph{configuration} $T$ is a counterclockwise triple $(H_0,H_1,H_2)$ with centres $c_q$ and orientations $t_q$. Put
\[
b(T)=\area(c_0c_1c_2)+f(e_{01})+f(e_{12})+f(e_{20}),
\]
each edge taken counterclockwise.

The \emph{transfer table} $D_5(r,c)$ is the bilinear interpolant of the $30\times21$ array of binary64 nodes in \path{runs/D5_nodes.npy} on the grid \path{runs/D5_bins.json}, for $r\in[r_{b0},4]$, $c\in[-1,0]$, with $r_{b0}=2.5483247845270696$ (the double above $R_{\mathrm{TH}}$ by $2.75\times10^{-16}$), and $D_5:=0$ for $r<r_{b0}$. The nodes lie in $[0,0.23347]$, so $0\le D_5\le D_{\max}:=0.2335$; node rows~$0,1$ and the column $c=0$ are exactly zero, so $D_5$ is continuous. (These properties of the pinned array are checked by \path{repro-1227/check_facts_1227.py}: its largest node is $0.233469873\ldots$.) If $T$ is obtuse with obtuse angle $\gamma_T$ and (unique) longest edge $l_T$, put $D_{\mathrm{out}}(T)=D_5(l_T,\cos\gamma_T)$; otherwise $D_{\mathrm{out}}(T)=0$. For $c>0$ let $\hat D(r,c)=\max\{D_5(r,c'):c'\in[-c,0]\}$, and $\hat D(r,c)=0$ for $c\le0$. Let $\hat C(T)=\sum_e\hat D(r_e,\cos\alpha_e)$, summed over the edges $e$ of $T$ other than the long edge of an obtuse $T$, where $\alpha_e$ is the angle of $T$ opposite $e$.

A configuration is \emph{admissible} if its three heptagons have pairwise disjoint interiors and its circumradius is at most $2$. Disjoint interiors give edge lengths $\ge 2u$ (disjoint inscribed discs), and circumradius $\le2$ gives edge lengths $\le4$.

\section{Saturation and density (L1)}\label{sec:L1}

Put $W_L(p)=p+[-L,L]^2$. The upper density of a packing $P$ is
\[
\delta^+(P)=\limsup_{L\to\infty}\ \sup_p\ (2L)^{-2}\sum_{H\in P}\area(H\cap W_L(p)).
\]
Windows centred at the origin are the case $p=0$ of the supremum, so the bound proved in Section~\ref{sec:L5}, which is uniform in $p$, covers them. Disc windows give the same bound, by the averaging in the proof of Corollary~\ref{cor:pessimum}.

\begin{lemma}[L1]\label{lem:L1}
Every packing $P$ lies in a saturated packing $P'$ (no heptagon can be added), and $\delta^+(P)\le\delta^+(P')$. For the centre set $C$ of a saturated packing: (a) $|c-c'|\ge2u$ for distinct $c,c'\in C$; (b) every open disc of radius $2$ meets $C$.
\end{lemma}
\begin{proof}
Order the packings containing $P$ by inclusion. A union of a chain is a packing, since any two members lie in one element of the chain. By Zorn's lemma there is a maximal element $P'$, which is saturated. Window sums are monotone under adding heptagons. (a) The discs $B(c,u)$ lie inside the heptagons and have disjoint interiors. (b) If the open disc of radius $2$ about $z$ contains no point of $C$, then $|z-c|\ge2$ for all $c\in C$, so the closed unit discs $B(z,1)$ and $B(c,1)$ have disjoint interiors for all $c\in C$, so a heptagon centred at $z$ could be added.
\end{proof}

From now on $P$ is saturated with centre set $C$.

\section{Delaunay facts (L2)}\label{sec:L2}

Fix $L\ge1$, a window centre $p=0$, and put $C_L=C\cap W_{L+20}$, a finite non-collinear set (by Lemma~\ref{lem:L1}(a),(b)). Let $\mathcal D_L$ be a Delaunay triangulation of $C_L$ in the sense of de Berg et al.\ \cite[Ch.~9]{dB08}: a triangulation of $\operatorname{conv}(C_L)$ with vertex set $C_L$ refining the Delaunay subdivision, cocircular faces being triangulated arbitrarily. We use only: \textbf{(E0)} the open circumdisc of every triangle of $\mathcal D_L$ contains no point of $C_L$. This fact is cited from \cite{dB08}, not reproved. A separate finite triangulation is used for each window; no infinite Delaunay subdivision is needed.

\begin{lemma}\label{lem:L21}
Let $T\in\mathcal D_L$ meet $W_{L+4}$. Then (a) its circumradius is $<2$, every edge lies in $[2u,4)$, and the three heptagons at its vertices form an admissible configuration; (b) the open circumdisc of $T$ contains no point of $C$; (c) every edge of $T$ is interior to $\operatorname{conv}(C_L)$ and is shared by exactly two triangles of $\mathcal D_L$.
\end{lemma}
\begin{proof}
(a) Take $x\in T\cap W_{L+4}$, and let $B(z,\rho)$ be the open circumdisc, $|x-z|\le\rho$. Suppose $\rho\ge2$. Put $z'=x$ if $|x-z|\le\rho-2$ and $z'=z+(\rho-2)(x-z)/|x-z|$ otherwise. Then $B(z',2)\subset B(z,\rho)$ and $|z'-x|\le2$; here $B(z',2)$ is taken open. So $B(z',2)\subset W_{L+8}\subset W_{L+20}$. By Lemma~\ref{lem:L1}(b), $B(z',2)$ contains a point of $C$, which lies in $C_L$ and in the circumdisc, contradicting (E0). Edges are chords, hence $<4$, and are $\ge2u$ by Lemma~\ref{lem:L1}(a).
(b) The circumdisc lies in $B(x,4)\subset W_{L+8}\subset W_{L+20}$, so it misses $C$ as it misses $C_L$.
(c) Suppose a point $q$ of $T$ lay on the boundary of $\operatorname{conv}(C_L)$. A supporting line gives an open half-plane with no point of $C_L$, containing $B(q+2.5n,2)$, $n$ the outward normal. As $q\in W_{L+8}$ (since $T$ meets $W_{L+4}$ and has diameter $<4$), this disc lies in $W_{L+8+4.5}\subset W_{L+20}$, and Lemma~\ref{lem:L1}(b) gives a contradiction. So $T$ is interior and each of its edges has two sides.
\end{proof}

\begin{lemma}[local Delaunay condition]\label{lem:L22}
Let $pq$ be an edge of $\mathcal D_L$ interior to $\operatorname{conv}(C_L)$ with adjacent triangles $pqa$, $pqb$. Then $\angle paq+\angle pbq\le\pi$.
\end{lemma}
\begin{proof}
By (E0), $b$ is not in the open circumdisc of $pqa$. By the inscribed angle theorem a point on $b$'s side of $pq$ sees $pq$ at angle exactly $\pi-\angle paq$ on the circle, more inside it, and less outside it.
\end{proof}

\begin{corollary}\label{cor:L23}
(a) Two triangles sharing an edge are not both obtuse at the angles opposite it. (b) If $T'$ is obtuse with obtuse angle $\gamma'$ opposite the shared edge $e$, and $T$ is the other triangle on $e$ with angle $\alpha$ opposite $e$, then $\cos\gamma'\ge-\cos\alpha$; in particular $\cos\alpha>0$.
\end{corollary}
\begin{proof}
(a) Two angles above $\pi/2$ sum to more than $\pi$. (b) $\gamma'\le\pi-\alpha$ and $\cos$ is decreasing on $[0,\pi]$.
\end{proof}

\section{Obtuse transfer (L3)}\label{sec:L3}

Let $\mathcal T_L^*$ be the triangles of $\mathcal D_L$ meeting $W_{L+4}$; by Lemma~\ref{lem:L21} they are admissible.

\begin{lemma}\label{lem:L31}
Let $T\in\mathcal T^*_L$ be obtuse at $\gamma$. Then the edge $l_T$ opposite $\gamma$ is the unique longest edge, $|l_T|>R_{\mathrm{TH}}$, and the triangle $N(T)$ across $l_T$ exists and is unique.
\end{lemma}
\begin{proof}
With other edges $a,b$: $c^2=a^2+b^2-2ab\cos\gamma>a^2+b^2\ge\max(a,b)^2+(2u)^2$, and $c^2>2(2u)^2$, so $c>R_{\mathrm{TH}}$. Existence and uniqueness of $N(T)$ is Lemma~\ref{lem:L21}(c).
\end{proof}

For obtuse $T$ move the amount $\mathrm{tr}(T)=D_5(|l_T|,\cos\gamma_T)$ from $N(T)$ to $T$. Put $D_{\mathrm{in}}(T)=\sum\mathrm{tr}(T')$ over obtuse $T'$ with $N(T')=T$, and
\[
b^*(T)=b(T)+D_{\mathrm{out}}(T)-D_{\mathrm{in}}(T).
\]

\begin{lemma}\label{lem:L32}
For $T\in\mathcal T_L^*$ meeting $W_L$, $D_{\mathrm{in}}(T)\le\hat C(T)$.
\end{lemma}
\begin{proof}
A triangle $T'$ with $N(T')=T$ shares an edge with $T$. Since $T$ meets $W_L$ and has diameter $<4$, $T$ lies in $W_{L+4}$, so $T'$ meets $W_{L+4}$ and belongs to $\mathcal T^*_L$; thus Lemmas~\ref{lem:L21} and~\ref{lem:L31} apply to it. Let $T'$ be obtuse with $N(T')=T$. The edge $e=l_{T'}$ is an edge of $T$, and by Corollary~\ref{cor:L23}(a) it is not the long edge of $T$ if $T$ is obtuse. For each edge $e$ of $T$ there is at most one such $T'$. For it $|e|=|l_{T'}|$ and $\cos\gamma_{T'}\in[-\cos\alpha_e,0)$ by Corollary~\ref{cor:L23}(b), so $\mathrm{tr}(T')\le\hat D(|e|,\cos\alpha_e)$. Sum over edges.
\end{proof}

\section{The inequalities proved by computation (L4) and the per-triangle bound}\label{sec:L4}

\begin{lemma}[canonical reduction]\label{lem:canon}
$b$, $D_{\mathrm{out}}$ and $\hat C$ are invariant under rigid motions, $t_q\mapsto t_q+2\pi/7$, cyclic relabelling, and reflection followed by counterclockwise relabelling. Every admissible $T$ is equivalent to one with $c_0=0$, $c_1=(d,0)$, $c_2=(x,y)$, where $c_0c_1$ is a longest edge, $y>0$, $0\le x\le d/2$, $t_q\in[0,2\pi/7)$, and
$2u\le d\le4$, $y\le d\sqrt3/2<3.5$, $y\ge u^2>0.8$, and, if $T$ is nonobtuse, $y\ge\sqrt2u>1.2$.
\end{lemma}
\begin{proof}
Invariance: $b$ depends on lengths, area and the differences $t-\varphi$; $D_{\mathrm{out}},\hat C$ depend on lengths and angles; under reflection every $f$ term is replaced by $f\circ m=f$ (Lemmas~\ref{lem:rev},~\ref{lem:sym}). Reduction (ties among longest edges are harmless: any choice lands in the domain): rotate a longest edge onto the $x$-axis; if $x>d/2$ reflect in the perpendicular bisector and relabel. Then $x\ge0$ because the angle at $c_0$ is at most the angle at $c_2$, hence at most $\pi/2$. Also $x\le d/2\le2$, and $y\le d\sqrt3/2$ since both other edges are at most $d$. Next $y=|c_0c_2||c_1c_2|/(2\rho)\ge(2u)^2/4=u^2$ with $\rho\le2$ the circumradius. If $T$ is nonobtuse at $c_2$ then $y^2\ge x(d-x)\ge x^2$ and $y^2\ge4u^2-x^2$, so $y^2\ge2u^2$.
\end{proof}

A \emph{canonical form} of $T$ is a choice of the coordinates of Lemma~\ref{lem:canon} (there may be several when $T$ has more than one longest edge). Write $E$ for the \emph{chart set}: the admissible $T$ with a canonical form that the map of Section~\ref{sec:chartmap} sends into one of the chart regions of Section~\ref{sec:tube}. Two statements are certified by computation.

\medskip\noindent\textbf{Statement (M).} For every admissible nonobtuse $T$: $b(T)\ge\tau$ if $T\notin E$ (M-off), and $b(T)\ge\acrit$ if $T\in E$ (M-on, from Theorem~\ref{thm:tube}; the sweep discards chart boxes without comparing to $\tau$, because at the double-lattice triangle $b=\acrit<\tau$).

\medskip\noindent\textbf{Statement (O).} For every admissible $T$ whose longest edge is $\ge\ell_{\mathrm O}$: $b(T)+D_{\mathrm{out}}(T)-\hat C(T)\ge\tau$. Here $\ell_{\mathrm O}=2.548000000000000042\ldots$ is the binary64 number nearest $2.548$; note $\ell_{\mathrm O}<R_{\mathrm{TH}}$.

\begin{lemma}[per-triangle bound]\label{lem:L33}
For every $T\in\mathcal D_L$ meeting $W_L$: $b^*(T)\ge\acrit$.
\end{lemma}
\begin{proof}
$T$ is admissible. If the longest edge is $<R_{\mathrm{TH}}$, then $T$ is not obtuse (Lemma~\ref{lem:L31}), so $D_{\mathrm{out}}=0$; a triangle $T'$ with $N(T')=T$ would give an edge $l_{T'}>R_{\mathrm{TH}}$ of $T$, impossible, so $D_{\mathrm{in}}=0$ and $b^*=b\ge\acrit$ by (M). If the longest edge is $\ge R_{\mathrm{TH}}>\ell_{\mathrm O}$, then by (O) and Lemma~\ref{lem:L32}, $b^*\ge b+D_{\mathrm{out}}-\hat C\ge\tau>\acrit$.
\end{proof}

\begin{lemma}[transfers cancel]\label{lem:L34}
For a finite set $\mathcal F$ of triangles of $\mathcal D_L$ meeting $W_L$, with a \emph{boundary edge} an edge whose other side is not in $\mathcal F$,
\[
\Bigl|\sum_{T\in\mathcal F}(b^*(T)-\area(T))\Bigr|\le(F_{\max}+D_{\max})\cdot\#\{\text{boundary edges}\},
\]
where $F_{\max}=0.2436$.
\end{lemma}
\begin{proof}
Expand the sum over pairs $(T,e)$, $e$ an edge of $T$: an $f$ term, plus $\mathrm{tr}(T)$ if $e=l_T$ with $T$ obtuse, minus $\mathrm{tr}(T')$ if $T'$ lies across $e$, is obtuse and $l_{T'}=e$. For an edge with both sides in $\mathcal F$ the two $f$ terms are $f(p)$ and $f(Rp)=-f(p)$ and cancel (Lemmas~\ref{lem:sym},~\ref{lem:rev}); at most one side is obtuse opposite $e$ (Corollary~\ref{cor:L23}(a)), and its $\mathrm{tr}$ appears once with $+$ and once with $-$. Each boundary edge contributes one $f$ term and at most one $\mathrm{tr}$ term.
\end{proof}

\subsection{What the sweeps cover}
Both statements are proved over canonical boxes in the variables $(d,x,y,t_0,t_1,t_2)$ with $c_0=(0,0)$, $c_1=(d,0)$, $c_2=(x,y)$. The \emph{main} sweep (for (M)) has $d\in[1.8019377358048,4]$, $x\in[0,2]$, $y\in[1.2,3.5]$; the \emph{obtuse} sweep (for (O)) has $d\in[2.548,4]$, $x\in[0,2]$, $y\in[0.8,3.5]$. In both, $t_1,t_2\in[-10^{-12},\,0.8975979010266552]$ (the upper value is $2\pi/7+10^{-12}$ rounded), and $t_0$ is cut into consecutive slices with endpoints at multiples of $1/50$ (nominal width $1/50$; the first and last differ, see below), with the slice $[0.78,0.80]$ of the main sweep cut again into ten of width $1/500$ (labels \texttt{main39a}--\texttt{main39j}). That gives $45$ obtuse slices and $44+10=54$ main slices, $99$ in total. The first slice starts at $-10^{-12}$ and the last ends at $0.8975979010266552$. The ranges for $d,x,y$ are justified by Lemma~\ref{lem:canon}: $d\ge2u=1.80193773580483825\ldots$ always, and the bounds on $y$ are as stated there. The box endpoints are binary64 numbers, chosen outward: the main lower length bound $1.801937735804800100\ldots$ is below $2u$; the obtuse lower bound $\ell_{\mathrm O}=2.548000000000000042\ldots$ is below $R_{\mathrm{TH}}=2.5483247845\ldots$; and the angle bounds $-9.99999999999999998\ldots\times10^{-13}$ and $0.897597901026655153\ldots$ lie outside $[0,2\pi/7]$.

\subsection{Choices that make the density argument independent of how $f$ and $D_5$ were found}
The soundness of Lemmas~\ref{lem:L33},~\ref{lem:L34} uses only (i) the symmetries of Lemma~\ref{lem:sym}, which hold for \emph{any} coefficient array because of the form $f=g-g\circ R+g\circ m-g\circ S$, (ii) $0\le D_5\le D_{\max}$ with $D_5$ continuous, (iii) the certified inequalities (M), (O). The least-squares or LP fitting that produced $f$ and $D_5$ plays no role in soundness.

\section{Averaging (L5)}\label{sec:L5}

\begin{theorem}[L5]\label{thm:L5}
For a saturated packing $P$ and any $p$,
\[
(2s)^{-2}\sum_H\area(H\cap W_s(p))\le A/(2\acrit)+O(1/s),
\]
with the constant independent of $p$ and $P$. Hence $\delta^+(P)\le A/(2\acrit)=\dDL$, and by Lemma~\ref{lem:L1} the same holds for every packing.
\end{theorem}
\begin{proof}
Take $p=0$, $L=s+5$, $N(t)=\#(C\cap W_t)$.
\emph{Area side.} A heptagon meeting $W_s$ has its centre in $W_{s+1}$, so the sum is at most $A\,N(L-4)$.
\emph{Window family.} Let $\mathcal F_L=\{T\in\mathcal D_L:T\subset W_L\}$; these triangles have disjoint interiors in $W_L$, so $\sum\area(T)\le4L^2$.
\emph{Angle count.} For $v\in C\cap W_{L-4}$, $v$ is interior to $\operatorname{conv}(C_L)$ (Lemma~\ref{lem:L21}(c) and its proof), so the triangles at $v$ surround it and their angles at $v$ sum to $2\pi$. Each such triangle has circumradius $<2$ and lies in $B(v,4)\subset W_L$, hence is in $\mathcal F_L$. Summing all angles of all triangles of $\mathcal F_L$ gives $\pi\#\mathcal F_L\ge2\pi N(L-4)$.
\emph{Boundary.} If $e$ is a boundary edge of $\mathcal F_L$ with $T\in\mathcal F_L$ on one side and $T'\notin\mathcal F_L$ on the other, then $T'$ meets $W_L$, has diameter $<4$ and a point outside $W_L$, so both endpoints of $e$ lie in the strip $W_L\setminus\operatorname{int}W_{L-4}$. Points of $C$ are $2u$-separated, so the discs $B(c,u)$ for $c$ in the strip are disjoint and lie in $W_{L+u}\setminus\operatorname{int}W_{L-4-u}$, of area $(2L+2u)^2-(2L-8-2u)^2=(8+4u)(4L-8)<(8+4u)4L$; the strip therefore holds at most $(8+4u)(4L)/(\pi u^2)$ points; a vertex has degree at most $((4+u)/u)^2-1<29$. So there are at most $\kappa L$ boundary edges, $\kappa=29(8+4u)\cdot4/(\pi u^2)$.
\emph{Combine.} By Lemmas~\ref{lem:L33},~\ref{lem:L34}, $\acrit\#\mathcal F_L\le\sum b^*\le4L^2+(F_{\max}+D_{\max})\kappa L$, so
$\sum_H\area(H\cap W_s)\le A N(L-4)\le A\#\mathcal F_L/2\le A(4L^2+c'L)/(2\acrit)$. Divide by $4s^2$.
\end{proof}

The proof of Theorem~\ref{thm:main} is therefore complete once (M-off), (O) and Theorem~\ref{thm:tube} (for (M-on)) are established. The first two are the content of the certificate of Section~\ref{sec:cert}; the last is proved next, with its side conditions certified by the tube check and its exact-endpoint replay (Section~\ref{sec:replay}).

\section{The inequality near the double lattice}\label{sec:tube}

At the double-lattice triangle $T_{\mathrm{DL}}$ (centres $(0,0)$, $(1.900968868,0)$ and $(1.032921632,\ 1.612520300)$; edge lengths $1.9010$, $1.8313$, $1.9150$) the inequality $b\ge\acrit$ is an equality, so no branch and bound can close its neighbourhood. We prove it there by a convexity argument along the contact curve.

\subsection{Setting}
Let $z=(z_1,\dots,z_6)\in\R^6$ be the displacement of two of the three heptagons from the double lattice (centre shift $(z_1,z_2)$ and turn $z_3$; centre shift $(z_4,z_5)$ and turn $z_6$), with the first heptagon fixed at $H(0,0)$; the reference orientations of the other two are $0$ and $\pi/7$. Number the heptagons $0,1,2$ and write $t_i$, $c_i$ for their orientations and centres. A \emph{contact} $(i,j,m,k)$ puts vertex $m$ of heptagon $j$, $v_{j,m}=c_j+(\cos,\sin)(t_j+2\pi m/7)$, on edge line $k$ of heptagon $i$, whose outward unit normal is $n_{i,k}=(\cos,\sin)(t_i+(2k+1)\pi/7)$. The double lattice has the five contacts
\[
(0,2,4,1),\ (1,0,0,3),\ (1,2,5,2),\ (2,0,1,4),\ (2,1,2,5),
\]
and $g_k(z)=n_{i,k'}\cdot(v_{j,m}-c_i)-u$ for the $k$-th of them $(i,j,m,k')$; $g_k<0$ means that the vertex is on the inner side of that edge line. Let $G=(g_1,\dots,g_5)$ and let $n$ be the generator of $\ker DG(0)$ with $n_2=1$. Let $v'\in\R^6$ be the row vector fixed below (the sixth row of the exported matrices $J^{\mathrm{lo}}_c$, the same in every chart) and put $\Phi(z)=(g_1,\dots,g_5,v'\cdot z)$. Write $b_\mu(z)$ for $b$ at the configuration $z$ with the correction $\mu$ in $f$.

\medskip\noindent\textbf{Definition of $\mu^*$.} Since $f$ is linear in its coefficients, $\nabla b_\mu(0)\cdot n=a+d\mu$ with two real constants $a,d$. The tube check encloses them in Arb,
\[
a\in[-3.4422016\times10^{-11}\pm7.72\times10^{-20}],\qquad d\in[-29.458662\pm3.41\times10^{-7}],
\]
so $d\ne0$, and we define $\mu^*:=-a/d$. The check encloses $\mu^*$ in $[-1.168485374\times10^{-12}\pm1.94\times10^{-22}]$, inside $M$. From here on $b=b_{\mu^*}$. Decimals written with $\approx$ or ``$\ldots$'' are approximations; the statements used in proofs are the enclosures and inequalities.

\medskip\noindent\textbf{Hypothesis H-DL.} $G(0)=0$; $\operatorname{rank}DG(0)=5$ with kernel $\R n$; $b(0)=\acrit$; $\nabla b(0)\cdot n=0$.

H-DL is discharged by computation, not by hand. The exact identities (the five contacts $g_k(0)=0$, $\area(T_{\mathrm{DL}})=A/(2\dDL)$, the Kuperberg--Kuperberg parallelogram, the translation edge) are checked in exact algebra over $\mathbb Q(c,s)$ by \path{src/dl_exact.py} (output \path{runs/dl_exact.log}). The nonvanishing of every denominator, isolating intervals for $c=\cos(\pi/7)$ and $s=\sin(\pi/7)$, the invertibility of the $5\times5$ block (determinant $\approx-0.0929$), an enclosure of the kernel vector (radius about $4\times10^{-35}$; the vector is used only through this enclosure, together with $\det\ne0$ and $v'\cdot n\ne0$) and strict interiority of the five contacts (smallest gap $\approx0.2196$) are certified in Arb at 400 bits by \path{src/dl_exact_cert.py} (output \path{runs/dl_exact_cert.log}). (The balls for $G(0)$ printed by the tube check contain zero; the proof that $G(0)=0$ is the exact algebra, not these balls.) Then $b(0)=\acrit$ follows from the area identity and $f=0$ on the two point-reflected edges ($R$-fixed) and the translation edge ($S$-fixed) by Lemma~\ref{lem:sym}. The condition $\nabla b(0)\cdot n=0$ is the definition of $\mu^*$.

\subsection{Charts}
A \emph{chart} $c$ has a centre $z_c$, radii $0<\eta_c\le\rho_c$, and an exported pair of float matrices $J_c^{\mathrm{lo}}\le J_c^{\mathrm{hi}}$ (entrywise) enclosing $D\Phi(z_c)$. The checker and the tube check both use the exact float matrix $J_c:=J_c^{\mathrm{lo}}$ (so no rounding argument is needed); its sixth row is $v'$, the same in every chart (checked). Let $r_c$ be the binary64 number next above the rounded product $\rho_c(1+\delta)$, $\delta=5\times10^{-10}$, and define the cubes $K_c=\{|J_c(z-z_c)|_\infty\le\rho_c\}\subset K'_c=\{|J_c(z-z_c)|_\infty\le r_c\}$. The \emph{chart region} is $E_c=\{z\in K_c:g_k(z)\le\eta_c\ (k\le5),\ |v'\cdot(z-z_c)|\le\eta_c\}$.

\emph{Which entries are charts.} The file \path{runs/charts_w030c.json} has $1531$ entries. The first $1530$ are marked certified; they are the charts, numbered $0,\dots,1529$ in file order (the numbering used by tag~16). The last entry is marked not certified: it is the step at which the producer's walk stopped. Neither the certificate checker (\path{polycheck_144.py}, line 977) nor the tube check reads it, and nothing is claimed about it.

\emph{The walks.} Chart $0$ is the \emph{central chart}: $z_0=0$ exactly. Put $s_c=v'\cdot z_c$. The forward walk is $0,1,\dots,954$, along which $s_c$ increases strictly; the backward walk is $0,955,956,\dots,1529$, along which $s_c$ decreases strictly. The \emph{consecutive pairs} $c\to c'$ are the $954+575=1529$ successive members of these two walks. The tube check builds the walks from the signs of the $s_c$ and checks their ordering. The graph on the $1530$ charts with these $1529$ edges is connected (one component; recomputed from the replay rows by \path{repro-1227/check_facts_1227.py}).

The following are certified in Arb, for each chart and each consecutive pair:
\begin{itemize}
\item[(A)] On $K'_c$ the touching vertex of each contact lies strictly inside the other six half-planes of its owner; so $g_k(z)<0$ implies overlap, and a non-overlapping $z\in K_c$ has $G(z)\ge0$.
\item[(B)] $\|D\Phi(z)J_c^{-1}-I\|_\infty\le q_c<1$ on $K'_c$.
\item[(C)] $w(z):=D\Phi(z)^{-T}\nabla b(z)$ has $w_1,\dots,w_5>0$ on $K'_c$.
\item[(D)] On $K'_c$, the second derivative along the contact curve, $\beta_2(z)=\xi^T\mathrm{Hess}\,b\,\xi+\nabla b\cdot\xi_2$ with $\xi=D\Phi^{-1}e_6$, $\xi_2=-D\Phi^{-1}(D^2G[\xi,\xi],0)$, is $\ge B_{2,c}>0$ (recorded minimum $\approx0.0623$).
\item[(E)] $\eta_c+\mathrm{off}_c<(1-q_c)r_c$, $\mathrm{off}_c=|G(z_c)|_\infty$ (worst ratio $\approx0.999999999567$).
\item[(G)] For each pair $c\to c'$, with $s^*=s_{c'}$: $|J_c(z_{c'}-z_c)|_\infty+\|J_cJ_{c'}^{-1}\|_\infty\,\mathrm{off}_{c'}/(1-q_{c'})<\rho_c$. So the point of $K'_{c'}$ with $\Phi=(0,s^*)$ lies in $K_c$ (worst ratio $\approx0.8744$).
\item[(W)] For each pair $c\to c'$, the same $s^*=s_{c'}$ lies in $I_c=[s_c-\eta_c,s_c+\eta_c]$ (worst ratio $\approx0.900$).
\item[(Ov)] The parameter windows $I_c$ and $I_{c'}$ of a pair overlap (worst gap $\approx-6.39\times10^{-5}$).
\end{itemize}
The labels are those of the tube check's log; there is no condition (F). The conditions are recomputed by a script that imports no producer code (\path{src/tube_check_indep_arb.py}, Arb at 160 bits). (E) is certified for the radius $r_c$, slightly larger than $\rho_c$; no claim is made for the cube of radius $\rho_c$. All conditions are checked on the $2^6$ closed Arb cells with centres $\pm r_c/2$ and radius $r_c/2$ in the coordinates $\zeta=J_c(z-z_c)$, which cover the cube $\{|\zeta|_\infty\le r_c\}$, that is $K'_c$. The branch and bound excludes only boxes lying in $E_c\subset K_c\subset K'_c$ for the same matrix $J_c=J_c^{\mathrm{lo}}$ (the checker multiplies by the ball $[J^{\mathrm{lo}}_c,J^{\mathrm{hi}}_c]\ni J_c$, Section~\ref{sec:cert}). Finally $v'\cdot n\neq0$ is certified.

\begin{theorem}[chart lemma]\label{thm:tube}
Assume H-DL, conditions (A)--(E) on $K'_c$ for every chart $c=0,\dots,1529$, and (G), (W), (Ov) for every consecutive pair of the two walks from chart~$0$, where $z_0=0$. Then every non-overlapping configuration in $\bigcup_cE_c$ has $b\ge\acrit$.
\end{theorem}
\begin{proof}
\emph{Step 1 (Banach chart).} Put $\Psi_c(\zeta)=\Phi(z_c+J_c^{-1}\zeta)$ on $Q=\{|\zeta|_\infty\le r_c\}$ (so $z_c+J_c^{-1}Q=K'_c$). By (B), $\|D\Psi_c-I\|\le q_c$, so $\Psi_c$ is injective on $Q$ (mean value inequality on the convex set $Q$), and every $p$ with $|p-\Psi_c(0)|_\infty\le(1-q_c)r_c$ is $\Psi_c(\zeta)$ for some $\zeta\in Q$: the map $\zeta\mapsto\zeta-(\Psi_c(\zeta)-p)$ is a $q_c$-contraction of $Q$. If the inequality on $p$ is strict, $\zeta$ is interior and $\Psi_c^{-1}$ is $C^2$ near $p$.

\emph{Step 2 (curve pieces).} For $s\in I_c$ the point $p=(0,s)$ satisfies $|p-\Phi(z_c)|\le\max(\mathrm{off}_c,\eta_c)<(1-q_c)r_c$ by (E), so $\gamma_c(s)=z_c+J_c^{-1}\Psi_c^{-1}(0,s)$ is the unique point of $K'_c$ with $\Phi=(0,s)$; it is $C^2$ with $\gamma_c'(s)=D\Phi(\gamma_c(s))^{-1}e_6=:F(\gamma_c(s))$.

\emph{Step 3 (one curve).} $F$ is $C^1$ on a neighbourhood of each $K'_c$. Let $\Gamma$ be the maximal solution of $z'=F(z)$, on the set where $D\Phi$ is invertible, with $\Gamma(0)=0$. Since $z_0=0$ we have $0\in K'_0$, $0\in I_0$, and $\Phi(0)=0$ by H-DL; so $\gamma_0=\Gamma$ on $I_0$ (uniqueness in $K'_0$ and Picard--Lindel\"of). Induct along each walk: suppose $\gamma_c=\Gamma$ on $I_c$, and let $c\to c'$ with $s^*=s_{c'}$. By (W), $s^*\in I_c\cap I_{c'}$. By (G), $\gamma_{c'}(s^*)\in K_c$, so by uniqueness in $K'_c\supset K_c$, $\gamma_{c'}(s^*)=\gamma_c(s^*)=\Gamma(s^*)$, and by ODE uniqueness $\gamma_{c'}=\Gamma$ on $I_{c'}$. Every chart lies on one of the walks, and consecutive windows meet (Ov), so $\Gamma$ is defined on the interval $J=\bigcup_cI_c$ and all charts follow this curve.

\emph{Step 4 (convexity).} Let $\beta=b\circ\Gamma$ on $J$. Then $\beta''(s)=\beta_2(\Gamma(s))\ge B_{2,c}>0$ for $s\in I_c$ by (D). So $\beta'$ is increasing. By H-DL, $\Gamma'(0)=D\Phi(0)^{-1}e_6$ is the vector $w$ with $DG(0)w=0$ and $v'\cdot w=1$, i.e.\ $w=n/(v'\cdot n)$, so $\beta'(0)=\nabla b(0)\cdot n/(v'\cdot n)=0$. Hence $\beta(s)\ge\beta(0)=\acrit$ on $J$.

\emph{Step 5 (off the curve).} Let $z\in E_c$ be non-overlapping and $s=v'\cdot z\in I_c$. By (A), $G(z)\in[0,\eta_c]^5$. For $t\in[0,1]$ the targets $p(t)=(t\,G(z),s)$ satisfy the strict bound of Step 1 (with $r_c$) by (E), so $z(t)=z_c+J_c^{-1}\Psi_c^{-1}(p(t))$ is a $C^1$ path in $K'_c$ from $\Gamma(s)$ ($t=0$) to $z$ ($t=1$). Differentiating $\Phi(z(t))=p(t)$ gives $D\Phi\,z'=(G(z),0)$, so $\frac{d}{dt}b(z(t))=\sum_{k\le5}w_k(z(t))g_k(z)\ge0$ by (C). Hence $b(z)\ge\beta(s)\ge\acrit$.
\end{proof}

\begin{remark}
The tube check also records, for each chart, a lower bound on the value of $\beta=b\circ\Gamma$ itself (not of $\beta''$, which is condition (D)); it is negative for two charts and is not used; the bound comes from Steps 3--4, which need (G), (W) and (Ov). Charts are used only in the main sweep (tag~16 below); the obtuse sweep uses none. No bound on the size of the chart regions is needed: a chart triangle whose longest edge is at least $R_{\mathrm{TH}}$ would be covered by (O), which does not use charts.
\end{remark}

\section{Computation and verification}\label{sec:cert}

This section summarises the computations. Formats, predicates, tables, hashes and commands are in the technical companion~\cite{Ma26tech}.

\subsection{What the sweeps prove}
The sweeps of Section~\ref{sec:L4} prove (M-off) and (O) on the canonical boxes; (M-on) comes from Theorem~\ref{thm:tube}. They are split into $99$ slices ($45$ obtuse, $54$ main), each with a manifest and a \emph{tape} that holds one record, a split or a leaf, for every node of its box tree. A leaf is closed in one of three ways: an exclusion (tags~6--15: the box violates the canonical form or the scope of the statement, or has no admissible point); membership in a certified chart region (tag~16, main sweep only), where Theorem~\ref{thm:tube} applies through the map of Appendix~\ref{sec:chartmap}; or a lower bound on the area functional (tags~17--20). The tag predicates and their relation to the lemmas are not restated here. See the technical companion~\cite{Ma26tech}.

\subsection{The certificate and the checker}
The $99$ tapes have $129{,}794{,}197$ nodes and $64{,}897{,}148$ leaves, of which $808{,}340$ are chart leaves, all in the slices \texttt{main39g} and \texttt{main39h}. All $99$ slices returned \texttt{FULL\_ACCEPT} from one checker build, \path{polycheck_144.py}, at $43.38$ single-thread CPU-hours. The \texttt{coverage} command of the same build returned \texttt{COVERAGE\_ACCEPT}: the root boxes cover the canonical domain, and $\tau>\acrit$ is verified in Arb.

The checker uses Arb ball arithmetic \cite{Arb} (python-flint 0.9.0) at 96 bits, and 192 bits on retry. It derives the box tree itself from the manifest root, so a tape cannot move or shrink a region; it re-proves every leaf; and its verification path calls none of the producer code (the producer is a numpy branch and bound). The independence is of arithmetic and implementation, not of the author or of the specification: both programs were written by AI systems under one author's direction, so a modelling error in the specification would be replicated.

An earlier checker build rejected one tag-16 leaf in each of \texttt{main39g} and \texttt{main39h} after retrying to depth~8. \path{polycheck_144.py} raises the retry limit for tag~16 from $8$ to $10$ and changes no other statement; both slices are then accepted in full. See the technical companion~\cite{Ma26tech}.

\subsection{The exact-endpoint tube replay}\label{sec:replay}
The archived tube checker chose some maxima of overlapping Arb balls by comparison or by a rounded binary64 key, which need not give an upper bound. Version v1.2 (\path{heptagon-packing} commit 715644e9) compares exact ball endpoints. Replayed on 27 December 2026 on the pinned inputs, it certified (A)--(E), (G), (W), (Ov), the reference enclosure and $\mu^*$ on all 1,530 charts and 1,529 consecutive pairs. Its per-chart rows are byte-identical to the pinned rows that the certificate checker reads. The smallest margin in (E) is $\approx2.52\times10^{-14}$ (chart~992), and two controls that must fail were rejected. The build that checked the slices pins the archived v1.1 tube source and log; a re-pinned build, \path{polycheck_144_v12.py}, pins the v1.2 files and has not been used to check a slice. The replay was run by the author's AI pipeline on the author's machine; it is not an independent human review. See the technical companion~\cite{Ma26tech}.

\subsection{Mutation and tamper tests}
Seven corruptions of the control tape \texttt{obt13} or of the slice index (a contact, a tag, a split axis, an input byte, the target $\tau$, the coefficient correction, a dropped slice) were all rejected. Chart-leaf changes on copies of \texttt{main39g} and \texttt{main39h} were tested mostly by sampled runs: wrong or missing chart records and large changes to the chart data were rejected, but some small changes were accepted (one chart centre moved by $10^{-10}$, every centre moved by $10^{-5}$, and $\rho_c:=\eta_c$). One full run on a \texttt{main39h} tape with one changed chart index rejected it at the changed leaf. See the technical companion~\cite{Ma26tech}.

\subsection{Reproduction}\label{sec:script}
The heptagon sources, the inputs and both tube checkers are in the public repository \url{https://github.com/LeeMarshall1113/heptagon-packing}; release v1.2 is also on Zenodo \cite{Ma26arch}. The certificate checker, the slice index, the 99 tapes and the receipts are not in a public repository; they are deposited as version v1.3 of the same Zenodo record \cite{Ma26cert}.
The script \path{repro-1227/verify_release.sh} runs the checks. Its default mode tests the procedure and does \emph{not} verify all 99 slices; a recorded run of it on 27 December 2026 passed every step. The full mode (\texttt{FULL=1}, about $43$ CPU-hours) has not been run as a whole; the 99 results above came from separate runs of \path{polycheck_144.py}. A run from an unpacked download of the published record has not been made. See the technical companion~\cite{Ma26tech}.

\section{The heptagon as a local pessimum}\label{sec:pessimum}

For a convex body $K$ let $\delta(K)$ be its packing density by congruent copies and $\delta_{\mathrm{DL}}(K)$ its optimal double-lattice packing density, both with disc windows as in \cite{Ka15}.

\begin{corollary}\label{cor:pessimum}
Let $H$ be the regular heptagon centred at the origin. There is $\varepsilon>0$ such that every convex body $K$ with $(1-\varepsilon)H\subseteq K\subseteq(1+\varepsilon)H$ satisfies $\delta(K)\ge\delta(H)$, and $\delta(K)=\delta(H)$ only if $K$ is an affine image of $H$. Thus the regular heptagon is a local minimum of the packing density among planar convex bodies.
\end{corollary}

\begin{proof}
By \cite[Thm.~2]{Ka15} there is $\varepsilon>0$ such that every such $K$ satisfies $\delta_{\mathrm{DL}}(K)\ge\delta_{\mathrm{DL}}(H)$, with equality only if $K$ is an affine image of $H$. The Kuperberg double lattice gives $\delta_{\mathrm{DL}}(H)\ge\dDL$, and Theorem~\ref{thm:main} gives $\delta(H)\le\dDL$ with disc windows too: the bound of Theorem~\ref{thm:L5} is uniform in the window centre $p$, and averaging it over $p$ gives $\area(\bigcup H_i\cap B_R)\le(2L)^{-2}\int_{B_{R+\sqrt2L}}\area(\bigcup H_i\cap W_L(p))\,dp$, so letting $R\to\infty$ and then $L\to\infty$ gives the disc-window bound. Since $\delta_{\mathrm{DL}}\le\delta$, we get $\delta(H)=\delta_{\mathrm{DL}}(H)=\dDL$. A double-lattice packing is a packing by congruent copies, so $\delta(K)\ge\delta_{\mathrm{DL}}(K)\ge\delta_{\mathrm{DL}}(H)=\delta(H)$, and equality forces $K$ to be an affine image of $H$.
\end{proof}

The implication is Kallus's; Theorem~\ref{thm:main} supplies its input. Whether the regular heptagon is the global minimum of the packing density among planar convex bodies remains open.

\section{What is and is not established}\label{sec:limits}

\begin{itemize}
\item The theorem rests on the following, none of which is an open mathematical hypothesis: (i) the geometric reduction of Sections~\ref{sec:setup}--\ref{sec:L5}, checked by two hostile AI audits and one further AI referee pass but \emph{not} read by a human referee; (ii) the statements (M) and (O) as the specification of what the checker verifies, in particular the mapping of tags to lemmas, which the author has checked against the checker source but no independent referee has; (iii) Arb/python-flint 0.9.0, numpy's \texttt{.npy} loader and the Python interpreter; (iv) the cited finite Delaunay facts from \cite{dB08}.
\item Nothing is formalised in Lean or any proof assistant.
\item The producer, the checker and the geometric proofs were produced by AI systems under the same author's direction. The checker is independent of the producer's \emph{arithmetic}, not of the author or of the specification.
\item H-DL is certified by the scripts named in Section~\ref{sec:tube}, except that the symbolic null vector in \path{src/dl_exact.py} does not finish and is replaced by an Arb enclosure, and $\nabla b(0)\cdot n=0$ is certified by the independent tube check and by \path{f_arb.py}, not by the \path{dl_exact} scripts. The statement of Theorem~\ref{thm:tube} in its present form has been audited by one AI pass only.
\item The retry limit for tag 16 had to be raised from $8$ to $10$ for two slices; the inequalities being proved did not change.
\item The seven-case mutation suite uses one control tape and no chart leaves; the chart-leaf mutations are sampled, and some small changes to the chart data are accepted.
\item L1 uses Zorn's lemma; density means the upper density of Section~\ref{sec:L1}.
\item The tube certificate used by the 808,340 chart leaves was replayed with exact endpoint comparisons by the author's AI pipeline; no independent human has reviewed it or the replay.
\end{itemize}

\section{AI disclosure and responsibility}\label{sec:ai}

The proofs, interval-arithmetic code, certificate producer and checker, and text of this manuscript were produced with AI systems (Claude, from Anthropic, and Codex, from OpenAI) working under the direction of the author, Lee Marshall. The AI systems generated the lemmas and proofs, wrote the branch-and-bound, tube and checker code, ran the sweeps and tests, and drafted the manuscript. Model versions recorded in commit messages include Claude Opus 5.5, Claude Fable 5.2 and Claude Sonnet 5.5; the reviews of 27 December 2026 used Claude Sonnet 5.6 and Codex (GPT-6); the version used in every session was not recorded. Two hostile AI audits (4--5 November 2026), further AI referee passes (8--9 December 2026), and, on 27 December 2026, a code audit and further AI reviews of the text attacked the argument and the checker and led to changes (the November reports are \path{AUDIT-2026-11-04.md} and \path{AUDIT2-2026-11-05.md} in \path{heptagon-packing}). \emph{To the author's knowledge no human referee has read this proof or the certificate code.} The only independent check known to the author is that of Bo Chen \cite{BC26} on release v1.0.1 (Section~\ref{sec:intro-check}); it was run by an AI-driven pipeline and did not examine the certificate of this paper. AI systems are not authors of this paper. The author takes full responsibility for all of its contents, including the references, however they were generated, and invites checking of the computations by anyone, using the script of Section~\ref{sec:script}.
The author has personally reviewed the manuscript, including the mapping of checker tags to lemmas against the checker source, and takes responsibility for its contents.

\appendix

\section{From canonical boxes to chart coordinates}\label{sec:chartmap}
The sweeps use the canonical coordinates $X=(d,x,y,t_0,t_1,t_2)$ of Lemma~\ref{lem:canon}: centres $C_0=(0,0)$, $C_1=(d,0)$, $C_2=(x,y)$, orientations $t_q$. The chart coordinates $z\in\R^6$ describe the triple relative to the double-lattice reference triple, with the first heptagon at $H(0,0)$ and reference centres $C^{\mathrm{ref}}_1,C^{\mathrm{ref}}_2$ (from \path{runs/dl_ref.json}) and reference orientation $0$ for the second heptagon and $\pi/7$ for the third. The map used by tag~16 (the single group \texttt{group} in \path{certified\_charts} and \path{Model.chart} of \path{polycheck_144.py}) is: relabel cyclically by the permutation $(\mathrm{new}\ 0,1,2)=(\mathrm{old}\ 1,2,0)$, with no reflection; rotate about $C_1$ by $\alpha=-t_1-4\pi/7$ (the angle $-t_1$ makes the new first heptagon $H(0,0)$ up to the symmetry $2\pi/7$, and the extra $-2$ turns of $2\pi/7$ are part of the rotation); write $(a_j,b_j)=R_\alpha(C_{\sigma(j)}-C_1)$ for the new second and third heptagons ($\sigma(1)=2$, $\sigma(2)=0$) and $\theta_j=t_{\sigma(j)}-t_1$. The group data set no further angle turns: $\theta_1,\theta_2$ are these differences themselves, not reduced or shifted modulo $2\pi/7$. Then
\[
z=\bigl(a_1-C^{\mathrm{ref}}_{1,x},\ b_1-C^{\mathrm{ref}}_{1,y},\ \theta_1,\ a_2-C^{\mathrm{ref}}_{2,x},\ b_2-C^{\mathrm{ref}}_{2,y},\ \theta_2-\pi/7\bigr),
\]
where the reference centres are widened to the intervals $[\mathrm{lo}-10^{-15},\mathrm{hi}+10^{-15}]$ that enclose them (\path{dl_exact_cert.py} certifies that this widening encloses the exact Kuperberg--Kuperberg point). The checker evaluates the five contact functions $g_k$ directly on the relabelled configuration and the six rows of $J_c(z-z_c)$ as balls.

\emph{Vertex labels.} The contacts $(i,j,m,k')$ name a vertex and an edge, so $g_k$ depends on which representative of each orientation is used. The checker uses angle $0$ for the new first heptagon and $\theta_1,\theta_2$ for the other two; vertex $m$ of new heptagon $j$ is at angle $\theta_j+2\pi m/7$ and edge line $k'$ of new heptagon $i$ has normal angle $\theta_i+(2k'+1)\pi/7$ (with $\theta_0=0$). Equivalently, the labels of the canonical configuration are all shifted by the same two steps: vertex $m$ of a new heptagon is the image of vertex $m+2 \pmod 7$ of the old one. This is the labelling under which $g_k(z)$ is the function of Section~\ref{sec:tube}, evaluated at the displayed $z$.

\emph{Invariance.} By Lemma~\ref{lem:canon}, $b$ is invariant under cyclic relabelling (it sums over the three counterclockwise edges), under rigid motions (the rotation $R_\alpha$ and the translation to $C_1$), and under $t_q\mapsto t_q+2\pi/7$ (the turns in $\alpha$). So $b(X)=b(z)$ and the chart theorem applies to canonical boxes mapped by this one group. Soundness needs no completeness: tag~16 discards a box only if its image lies in some $E_c$, and every such configuration satisfies $b\ge\acrit$ by Theorem~\ref{thm:tube}. If the single group failed to cover some neighbourhood of the double-lattice triple, the sweep would simply fail to close there and no complete tape would exist.

\end{document}